\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\D}{\mathcal D}
\newcommand{\CM}{\mathrm{CM}}
\title{Classical-Memory Boundaries for an Initialized\\Two-Qubit Exchange Process: Depolarization and Phase-Covariant Noise}
\author{Lin Tao\\[3pt]\small Independent Researcher, Shanghai, China\\\small teller.lin@outlook.com \quad ORCID: 0009-0004-1291-515X}
\date{27 December 2026 (Revision 3, disclosure update)}
\begin{document}
\maketitle
\begin{abstract}
We classify classical memory in a two-qubit process initialized in
\(\ket{10}\), with two identical excitation-exchange collisions and one
arbitrary system intervention between them. The physical process is an
initialized, three-leg Choi operator of trace two. Writing
\(u=\sin^2\theta\), where \(\theta\) is the exchange angle, and
\(0\leq\eta\leq1\) for the retention of a depolarizing channel, we prove
that for \(0<u<1\) the process admits a purely classical private memory
if and only if \(\eta\leq1/3\) when depolarization acts on the
environment or on the system before the intervention, and if and only
if \(\eta\leq(1-u)/(1+u)\) when it acts on the returned system.
The singular endpoints \(u=0,1\) are memoryless for every retention.
Necessity follows from negative partial transpose on the causal cut of
the actual comb. Sufficiency is operational: for the pre-intervention
placements we give measure-and-prepare realizations, and at the
post-intervention boundary we give two replacement channels and four
phase-dependent channels correlated with an explicit positive initial
ensemble. Every conditional channel is trace preserving, and the
decomposition reproduces the entire process operator. This establishes
a model-specific equality between the classical-memory and
positive-partial-transpose regions and identifies the significance of
the temporal placement of system noise.
We further determine the exact PPT region for a general
phase-covariant channel on the returned system. A rational physical
point is PPT yet outside the operational classical-memory cone:
two kernel constraints and individual conditional trace preservation
yield a face obstruction, and a global finite-penalty dual witness
has exact negative value \(-9/112\) on the trace-two comb.
A specified strictly CP, strictly PPT nonunital perturbation also
has negative witness value. This disproves the extrapolation of
the isotropic equality to that physical noise family, without
claiming a complete CM classification or optimized robustness.
At the fixed angle \(u=3/4\) and zero affine translation we also
give an exact real five-moment characterization of operational
classical memory, with at most six moment atoms. The sharp axial
boundary at longitudinal retentions \(b=-1/7,0,1/7\) is respectively
\(a=0,\sqrt7/10,2/7\). At the center a global all-latitude
polynomial dual and six individually trace-preserving conditional
labels match exactly. The exact membership hull is not a claim
of a closed-form full phase diagram.
\end{abstract}

\section{Introduction}

The operational approach to quantum Markovianity~\cite{Pollock2018}
accounts for the effect of interventions rather than only reduced
state trajectories. The process-matrix treatment of classical and
quantum memory~\cite{Giarmatzi2021} asks whether information retained
between interventions requires a persistent quantum degree of freedom
or can be simulated by a private classical register. For an initialized
process with one open intervention, the classical-memory model is a
mixture of initial states and conditional future channels. The
constraint that each future factor is a channel is essential:
separability of a process operator across the relevant cut is not
sufficient in general~\cite{Nery2021,Taranto2024}.

We study an exactly specified two-qubit exchange circuit with a fixed
initial state and compare three placements of one depolarizing
channel. Noise on either member of the system--environment pair
before the intervention has a different effect from noise on the
returned system. The latter need not destroy information that bypasses
the intervention in the environment. We determine the exact
operational threshold for each placement.

The central construction concerns the post-intervention boundary. A
six-label ensemble, together with explicit conditional channels,
reproduces the full process there. This is not an inference from
positive partial transpose (PPT), from a restricted family of
trajectories, or from separable positive factors alone. The circuit
contains neither a selectable first input before the first collision
nor an additional intervention.

After establishing the depolarizing results, Sec.~\ref{sec:phase}
keeps the very same initialized process and intervention and replaces
only the post-intervention depolarization by a phase-covariant
channel. We derive the full PPT region for that noise family and
prove by a global operational dual certificate that PPT is no longer
sufficient for CM. The general separation is known; the issue is its
presence in this specific physical family.

Section~\ref{sec:unitalcm} specializes the phase-covariant setting
to a fixed angle and real unital axial noise, retains the same
operational class, and derives a finite moment criterion and
three sharp boundary values. The new center proof uses a global
conditional-channel support inequality and an attaining ensemble,
rather than assuming that a restricted ensemble is optimal.

\section{Physical circuit and process convention}
\label{sec:model}
The system \(S\) and environment \(E\) are qubits. In the ordered
\(S,E\) basis \(00,01,10,11\), both collisions use the same unitary
\begin{equation}
 U_\theta=\begin{pmatrix}
 1&0&0&0\\0&c&-\ii s&0\\0&-\ii s&c&0\\0&0&0&1
 \end{pmatrix},\qquad
 c=\cos\theta,\quad s=\sin\theta,\quad u=s^2 .
 \label{eq:U}
\end{equation}
The initial state is \(\ket{1}_S\ket{0}_E\). After the first collision,
\begin{equation}
 \ket{\psi}_{AE}=c\ket{10}-\ii s\ket{01},\qquad
 \rho=\proj{\psi},\qquad \rho_A=\operatorname{diag}(u,c^2).
 \label{eq:psi}
\end{equation}
The system incident on the intervention is \(A\); the system returned
by it is \(B\); the system emerging from the second collision is \(C\).
A complete system instrument consists of completely positive (CP)
subchannels \(\{\mathcal M_m:A\to B\}\) whose sum is CP trace preserving
(CPTP). A terminal measurement consists of effects \(\{H_b\}\) on \(C\)
summing to identity. The environment is inaccessible.

For retention \(0\leq\eta\leq1\), let
\begin{equation}
 \D_\eta(X)=\eta X+(1-\eta)\tr(X)I/2 .
 \label{eq:depol}
\end{equation}
The chronological placements of this channel are specified in
Table~\ref{tab:placement}. Environment noise between the two collisions
commutes with any system subchannel, including a single instrument
outcome.
\begin{table}[htbp]
 \centering
 \caption{Circuit operations after the first collision, in chronological
 order, before terminal measurement.}
 \label{tab:placement}
 \begin{tabular}{@{}ll@{}}
 \toprule
 Placement & Operation sequence\\
 \midrule
 Environment (\(E\)) & \(\D_{\eta,E}\ \to\ \mathcal M_m\ \to\ U_\theta\)\\
 System before (\(\mathrm{pre}\)) & \(\D_{\eta,A}\ \to\ \mathcal M_m\ \to\ U_\theta\)\\
 System after (\(\mathrm{post}\)) & \(\mathcal M_m\ \to\ \D_{\eta,B}\ \to\ U_\theta\)\\
 \bottomrule
 \end{tabular}
\end{table}

Use the unnormalized channel Choi convention
\begin{equation}
 J(\Lambda)=\sum_{i,j=0}^1 \ket{i}\!\bra{j}
               \otimes\Lambda(\ket{i}\!\bra{j}).
 \label{eq:choi}
\end{equation}
A channel has \(J(\Lambda)\geq0\) and
\(\tr_{\rm out}J(\Lambda)=I_{\rm in}\).
For a pre-intervention joint state \(\Omega_{AE}\) define the
realignment of the second unitary,
\begin{equation}
 R_{(b,k),(e,g)}=(U_\theta)_{(k,g),(b,e)},\qquad
 R=\begin{pmatrix}
 1&0&0&c\\0&0&-\ii s&0\\0&-\ii s&0&0\\c&0&0&1
 \end{pmatrix}.
 \label{eq:R}
\end{equation}
Here \(b,k\) label \(B,C\), \(e\) is the input environmental index to
the second unitary, and \(g\) its output index.
The process on \(ABC\) is
\begin{equation}
 W(\Omega)=(I_A\otimes R)(\Omega_{AE}\otimes I_g)
                         (I_A\otimes R)^\dagger .
 \label{eq:W}
\end{equation}
In the pure case \(\Omega=\proj{x}\), this follows from
\(W=\sum_g\proj{v_g}\), with
\begin{equation}
 (v_g)_{abk}=\sum_e x_{ae}(U_\theta)_{kg,be}.
 \label{eq:amplitudes}
\end{equation}
Here \(b\) is the reference index of the formal unnormalized Bell
vector generating the channel Choi operator, not a new physical input.
The mixed-state expression follows by linearity. Unitarity in
\eqref{eq:amplitudes} establishes
\begin{equation}
 W\geq0,\quad \tr_C W=\Omega_A\otimes I_B,\quad
 \tr\Omega_A=1,\quad \tr W=2.
 \label{eq:norm}
\end{equation}
The normalized Choi state is \(W/2\). The joint outcome probability
is
\begin{equation}
 p(m,b)=\tr\!\left[W(J(\mathcal M_m)^{\mathsf T}\otimes H_b)\right].
 \label{eq:tester}
\end{equation}
The transpose here acts on both \(A,B\) in the computational basis.
Summing over the outcomes gives unity by \eqref{eq:norm}. The
entanglement test below instead transposes \(A\) alone.

The three physical operators are
\begin{align}
 W_E&=W((\id_A\otimes\D_{\eta,E})(\rho)),\label{eq:WE}\\
 W_{\rm pre}&=W((\D_{\eta,A}\otimes\id_E)(\rho)),\label{eq:Wpre}\\
 W_{\rm post}&=(\id_A\otimes\D_{\eta,B}\otimes\id_C)(W(\rho)).
 \label{eq:Wpost}
\end{align}
For the last equality, noise on the physical returned system appears
through its transpose-superoperator on reference \(B\), which equals
\(\D_\eta\) in this convention. This follows, for example, by writing
depolarization as Pauli conjugations with probabilities
\((1+3\eta)/4,(1-\eta)/4,(1-\eta)/4,(1-\eta)/4\);
the sign under transposition of \(Y\) cancels in conjugation.
All operators satisfy \eqref{eq:norm}; the prefix is \(\rho_A\)
for \(E,\mathrm{post}\) and \(\D_\eta(\rho_A)\) for
\(\mathrm{pre}\).

\section{Classical memory and main result}
\label{sec:main}

For this initialized one-slot process the operational
classical-memory model~\cite{Giarmatzi2021,Nery2021,Taranto2024}
is exactly
\begin{equation}
 W=\sum_x X_x^A\otimes T_x^{BC},\qquad
 X_x\geq0,\quad\sum_x\tr X_x=1,\qquad
 T_x=J(\Lambda_x)\geq0,\quad\tr_C T_x=I_B .
 \label{eq:CM}
\end{equation}
Indeed, prepare \(X_x/\tr X_x\) with probability \(\tr X_x\),
store only \(x\), perform the actual intervention, and apply the
conditional channel \(\Lambda_x\) to its returned system. Zero
branches are omitted. Conversely a classical-register realization
conditioned on its private history has exactly such subnormalized
initial states and deterministic future channels; subsequent private
randomness can be absorbed into the channels. The same argument
applies to a continuous label with an integral instead of a sum.
Our realizations are finite.

For every complete intervention and terminal measurement, this
model gives
\begin{equation}
 p(m,b)=\sum_x\tr[H_b\Lambda_x(\mathcal M_m(X_x))].
 \label{eq:record}
\end{equation}
It uses one common family of states and channels for all outcomes,
without reading the laboratory's outcome labels, retaining quantum
memory, or postselecting. Classical memory implies positivity of
\(W^{T_A}\) across \(A\,|\,BC\). The converse is not generally true
because each \(T_x\) must be a channel, not merely a positive factor.

\begin{theorem}
\label{thm:main}
For the circuit \eqref{eq:U}--\eqref{eq:Wpost} and \(0<u<1\),
the following are equivalent: the process admits a classical-memory
realization \eqref{eq:CM}; \(W^{T_A}\geq0\); and
\(\eta\leq\eta_{\rm c}\), where
\begin{equation}
 \eta_{\rm c}=\begin{cases}
 1/3,&E\ \text{or}\ \mathrm{pre},\\[2pt]
 (1-u)/(1+u),&\mathrm{post}.
 \end{cases}
 \label{eq:threshold}
\end{equation}
For \(\eta>\eta_{\rm c}\) the process is negative partial transpose
(NPT) on \(A\,|\,BC\) and cannot be realized with classical memory.
At \(u=0\) and \(u=1\), the process is memoryless for every \(\eta\)
and all three placements.
\end{theorem}

We prove the interior cases separately, giving explicit operational
realizations at equality and throughout the permitted region. We
treat the endpoints directly in Sec.~\ref{sec:endpoints}.

\section{Environment and pre-intervention system noise}

\subsection{Necessity on the physical comb}

Let \(\Omega_E=(\id\otimes\D_\eta)(\rho)\) and
\(\Omega_{\rm pre}=(\D_\eta\otimes\id)(\rho)\).
After partial transpose on \(A\), the only coupled block of
\(\Omega_E^{T_A}\) on \(\ket{00},\ket{11}\) is
\begin{equation}
 L_E=\begin{pmatrix}
 u(1-\eta)/2 & \ii cs\eta\\
 -\ii cs\eta & c^2(1-\eta)/2
 \end{pmatrix}.
 \label{eq:LE}
\end{equation}
The block \(L_{\rm pre}\) has the two diagonal elements exchanged.
The isolated entries at \(\ket{01},\ket{10}\) are nonnegative.
Both determinants equal
\begin{equation}
 \det L=\frac{u(1-u)(1+\eta)(1-3\eta)}{4}.
 \label{eq:Ldet}
\end{equation}
For \(0<u<1\) the blocks are positive if and only if
\(\eta\leq1/3\). The vectors \((c,\ii s)^{\mathsf T}\) for \(L_E\)
and \((s,\ii c)^{\mathsf T}\) for \(L_{\rm pre}\) both have
quadratic form \(u(1-u)(1-3\eta)\), strictly negative above
the threshold, including at \(\eta=1\).

The realignment determinant is \(\det R=s^4\); since \(s\ne0\)
in the interior, the congruence
\begin{equation}
 W^{T_A}=(I\otimes R)(\Omega^{T_A}\otimes I_g)(I\otimes R)^\dagger
 \label{eq:congruence}
\end{equation}
preserves inertia. A negative vector \(v\) of \(\Omega^{T_A}\)
lifts to a negative direction of the physical \(W^{T_A}\) by
\((I\otimes R^\dagger)^{-1}(v\otimes\ket g)\). Thus positivity
or negativity is evaluated on the actual three-leg comb.

For an independent block check, in zero-based \(ABC\) order
\(000,\ldots,111\) the nontrivial principal blocks of \(W^{T_A}\)
are on \((0,3,5)\) and \((2,4,7)\), with isolated entries at
\(1,6\). Direct expansion gives for both placements
\begin{align}
 \Delta_1&=-c^2s^{10}(1+\eta)^2(3\eta-1)/8,\nonumber\\
 \Delta_2&=-c^4s^8(1+\eta)^2(3\eta-1)/8 .
 \label{eq:actualpre}
\end{align}
These are determinants of blocks of the partial transpose of \(W\),
not of the normalized state \(W/2\).

\subsection{Constructive sufficiency}

Measure-and-prepare channels are entanglement breaking
\cite{Horodecki2003}. For the particular depolarizing channel we
exhibit the realization explicitly. Take four unit tetrahedral
vectors \(\boldsymbol n_x\) with
\(\sum_x\boldsymbol n_x=0\) and
\(\sum_x\boldsymbol n_x\boldsymbol n_x^{\mathsf T}=4I_3/3\).
For \(\eta\leq1/3\) set
\begin{equation}
 Q_x=(I+\boldsymbol n_x\cdot\boldsymbol\sigma)/4,\qquad
 \sigma_x=(I+3\eta\boldsymbol n_x\cdot\boldsymbol\sigma)/2.
 \label{eq:tetra}
\end{equation}
The \(Q_x\) form a POVM and \(\sigma_x\) are density matrices.
The two tetrahedral moment identities, applied to a Bloch vector
and extended by linearity, give
\begin{equation}
 \D_\eta(Y)=\sum_x\tr(Q_xY)\sigma_x .
 \label{eq:measureprepare}
\end{equation}
For environment noise choose
\begin{align}
 X_x&=\tr_E[(I\otimes Q_x^{1/2})\rho(I\otimes Q_x^{1/2})],\nonumber\\
 \Lambda_x(Y)&=\tr_E[U_\theta(Y\otimes\sigma_x)U_\theta^\dagger].
 \label{eq:Eensemble}
\end{align}
Then \(\Omega_E=\sum_x X_x\otimes\sigma_x\) and
\(\sum_x X_x=\rho_A\); the conditional channels are CPTP.
For pre-intervention system noise choose
\begin{align}
 Z_x&=\tr_A[(Q_x^{1/2}\otimes I)\rho(Q_x^{1/2}\otimes I)],
 \quad p_x=\tr Z_x,\nonumber\\
 X_x&=p_x\sigma_x,\qquad
 \Lambda_x(Y)=\tr_E[U_\theta(Y\otimes Z_x/p_x)U_\theta^\dagger]
 \quad(p_x>0).
 \label{eq:preensemble}
\end{align}
If \(p_x=0\), take any CPTP future channel for the zero-weight branch.
Then \(\Omega_{\rm pre}=\sum_x\sigma_x\otimes Z_x\).
The \(X_x\) are positive, sum to \(\D_\eta(\rho_A)\), and have total
trace one. The future environmental state in either construction
can be prepared freshly from the label \(x\). The two joint-state
identities imply the physical decomposition \eqref{eq:CM}, including
at \(\eta=1/3\). They complete both pre-intervention cases.

\section{Post-intervention system noise}
\label{sec:post}

\subsection{Reference coordinate and exact NPT boundary}

Introduce the unnormalized vector \(\ket{I}=\ket{00}+\ket{11}\) and
\begin{equation}
 F=\begin{pmatrix}0&-\ii s\\c&0\end{pmatrix},
 \qquad \ket\psi=(F\otimes I)\ket I .
 \label{eq:F}
\end{equation}
Let \(J_{\rm bare}\) and \(J_\eta^{\rm ref}\) be the purely mathematical
reference-coordinate operators on \(\widetilde A BC\)
\begin{align}
 J_{\rm bare}&=(I\otimes R)(\proj{I}\otimes I_g)(I\otimes R)^\dagger,
 \nonumber\\
 J_\eta^{\rm ref}&=(\id\otimes\D_{\eta,B}\otimes\id)(J_{\rm bare}).
 \label{eq:J}
\end{align}
Their trace is four and their \(C\)-trace is
\(I_{\widetilde A}\otimes I_B\). The actual process is
\begin{equation}
 W_{\rm post}=(F\otimes I_{BC})J_\eta^{\rm ref}
                              (F^\dagger\otimes I_{BC}).
 \label{eq:Wcong}
\end{equation}
It has trace two and the correct prefix \(FF^\dagger=\rho_A\).
This coordinate change does not add a freely preparable input
or enable physical filtering.

For the explicit matrix put
\begin{align}
 a&=[1+u+\eta(1-u)]/2,& b&=(1-\eta)(1-u)/2,\nonumber\\
 d&=[1+u-\eta(1-u)]/2,& e&=(1+\eta)(1-u)/2 .
 \label{eq:abcd}
\end{align}
In zero-based computational order on \(\widetilde A BC\),
\(J_\eta^{\rm ref}\) has diagonal \((a,b,d,e,e,d,b,a)\).
Its strict upper triangle has the following nonzero entries:
\begin{equation}
 \begin{array}{c|rrrrrr}
 (i,j)&(0,3)&(0,5)&(2,4)&(2,7)&(3,5)&(4,7)\\ \hline
 J_{ij}^{\rm ref}&c\eta&\ii s\eta&-\ii cs\eta&-\ii s\eta&\ii cs\eta&c\eta
 \end{array}.
 \label{eq:Jentries}
\end{equation}
All unlisted off-diagonals vanish except for the Hermitian conjugates.
These entries follow by expanding \eqref{eq:J} or by the
amplitudes \eqref{eq:amplitudes} with the Pauli-depolarized second input.

After transposing \(\widetilde A\), the two coupled blocks have
indices \((0,3,6)\) and \((1,4,7)\), and the other two entries
are \(d\). The first block is
\begin{equation}
 K=\begin{pmatrix}
 a&c\eta&\ii cs\eta\\c\eta&e&\ii s\eta\\
 -\ii cs\eta&-\ii s\eta&b
 \end{pmatrix}.
 \label{eq:K}
\end{equation}
Set
\begin{align}
 f&=\eta(1+u)+u-1,\qquad t=(1-u)/(1+u),\nonumber\\
 Q&=(1-u^2)(1-\eta)(1+3\eta)+4\eta u^2 .
 \label{eq:fQ}
\end{align}
Both determinants in the reference coordinate are \(-fQ/8\), with
\(Q>0\) throughout \(0<u<1,\ 0\leq\eta\leq1\). In the actual
\(W_{\rm post}^{T_A}\), the blocks on \((0,3,5)\), \((2,4,7)\)
have determinants
\begin{equation}
 \Delta_1=-c^2s^4 fQ/8,\qquad \Delta_2=-c^4s^2 fQ/8,
 \label{eq:postdet}
\end{equation}
and the isolated entries are \(s^2d,c^2d\).
These prefactors refer to the trace-two physical operator.
Alternatively, the reference vector \(v=(0,-\ii s,1)^{\mathsf T}\)
in \(K\) satisfies
\begin{equation}
 v^\dagger Kv=ue+b-2u\eta=-\tfrac12(1+u)f.
 \label{eq:negative}
\end{equation}
For \(\eta>t\) this is strictly negative.
In the interior \(F\) is invertible; the embedded reference vector
is lifted by \((F^{\mathsf T}\otimes I)^{-1}\), as follows from
\(
 W_{\rm post}^{T_A}=(F^*\otimes I)
 (J_\eta^{\rm ref})^{T_{\widetilde A}}(F^{\mathsf T}\otimes I).
\)
This proves NPT for the physical comb. We next prove the positive
side by constructing a realization rather than by a determinant sign.

\subsection{Six conditional channels and initial states}
\label{sec:six}

At \(t=c^2/(1+u)\), take two pole labels \(j=0,1\) and four
equatorial labels \(z\in\mathcal Z=\{1,\ii,-1,-\ii\}\).
Their reference vectors and weights are
\begin{align}
 a_j&=\ket j,&w_j&=u,\nonumber\\
 a_z&=(\ket0+z\ket1)/\sqrt2,&w_z&=c^2/2.
 \label{eq:labels}
\end{align}
They satisfy \(\sum_x w_x\proj{a_x}=I_{\widetilde A}\).
For a pole \(j\) use the replacement channel
\(\Lambda_j(Y)=\tr(Y)\proj j\), namely
\begin{equation}
 T_j=I_B\otimes\proj j,\qquad L_{j,b}=\ket j\!\bra b,\ b=0,1.
 \label{eq:poles}
\end{equation}
The \(L_{j,b}\) are Kraus operators satisfying completeness.

For each equatorial label define
\begin{align}
 p_z&=(\ket0-\ii s\bar z\ket1)/\sqrt{1+u},&
 q_z&=(-\ii s\ket0+\bar z\ket1)/\sqrt{1+u},\nonumber\\
 V_z&=(p_z\ \ q_z), & k_z&=c\bar z.
 \label{eq:pq}
\end{align}
Both vectors have norm one and their inner product is zero, so
\(V_z\) is unitary. The two Kraus operators for the label \(z\) are
\begin{align}
 L_{z,+}&=\sqrt{(1+c)/2}\,V_z\operatorname{diag}(\bar z,1),
 \nonumber\\
 L_{z,-}&=\sqrt{(1-c)/2}\,V_z\operatorname{diag}(\bar z,1)Z,
 \qquad Z=\operatorname{diag}(1,-1).
 \label{eq:kraus}
\end{align}
The weights are nonnegative even for signed \(c,s\), and the
Kraus squared products sum to \(I_B\).
The corresponding Choi matrix in \(B\)-block form is
\begin{equation}
 T_z=\begin{pmatrix}
 \proj{p_z} & k_z\ket{p_z}\!\bra{q_z}\\
 \bar k_z\ket{q_z}\!\bra{p_z} & \proj{q_z}
 \end{pmatrix}.
 \label{eq:Tz}
\end{equation}
It is positive and has \(\tr_C T_z=I_B\) for each label,
also immediately from orthonormality of \(p_z,q_z\).
The possibly nonzero eigenvalues are \(1+c,1-c\); rank loss
does not invalidate trace preservation.

The physical subnormalized states are
\(X_x=w_xF\proj{a_x}F^\dagger\), explicitly
\begin{align}
 X_0&=uc^2\proj1,\quad X_1=u^2\proj0,\nonumber\\
 X_z&=\frac{c^2}{4}
    \begin{pmatrix} u&-\ii scz\\ \ii sc\bar z&c^2\end{pmatrix}.
 \label{eq:X}
\end{align}
They are manifestly positive from the outer-product representation.
Their probabilities are \(uc^2,u^2,c^2/4\) for each of the
four equator labels; the trace sum is \(u+c^2=1\).
Their operator sum is \(\rho_A\). Thus the six states and six
CPTP channels are individually legitimate physical ensemble
components.

\subsection{Full operator equality}

The reference-coordinate identity is
\begin{equation}
 J_t^{\rm ref}=u\sum_{j=0}^1 \proj j\otimes T_j+
        \frac{c^2}{2}\sum_{z\in\mathcal Z}\proj{a_z}\otimes T_z.
 \label{eq:Jidentity}
\end{equation}
For a complete entrywise proof, expand the blocks of \(T_z\):
\begin{align}
 (1+u)\proj{p_z}&=\begin{pmatrix}1&\ii sz\\-\ii s\bar z&u\end{pmatrix},
 \nonumber\\
 (1+u)\proj{q_z}&=\begin{pmatrix}u&-\ii sz\\\ii s\bar z&1\end{pmatrix},
 \nonumber\\
 (1+u)k_z\ket{p_z}\!\bra{q_z}
 &=c\begin{pmatrix}\ii s\bar z&1\\u\bar z^2&-\ii s\bar z\end{pmatrix}.
 \label{eq:products}
\end{align}
The lower off-diagonal block is the adjoint of the last expression.
Multiplying by
\(\proj{a_z}=\tfrac12\left(\begin{smallmatrix}1&\bar z\\z&1\end{smallmatrix}\right)\),
use \(\frac14\sum_{z\in\mathcal Z}z^\ell=0\)
for \(\ell=\pm1,\pm2,\pm3\), and \(1\) for \(\ell=0\).
No other exponents occur. Adding the pole terms, the resulting
diagonal is
\[
 (u+t,ut,u+ut,t,\ t,u+ut,ut,u+t).
\]
The complete list of nonzero strict upper-triangular entries is
\begin{equation}
 \begin{array}{c|rrrrrr}
 (i,j)&(0,3)&(0,5)&(2,4)&(2,7)&(3,5)&(4,7)\\ \hline
 &ct&\ii st&-\ii cst&-\ii st&\ii cst&ct
 \end{array}.
 \label{eq:boundaryentries}
\end{equation}
The other entries are zero or fixed by Hermitian conjugation.
Equations~\eqref{eq:abcd}--\eqref{eq:Jentries} at \(\eta=t\)
give \(a=u+t,\ b=ut,\ d=u+ut,\ e=t\) and precisely
\eqref{eq:boundaryentries}. This proves every entry of
\eqref{eq:Jidentity}, including the coherences.

Applying the physical congruence \eqref{eq:Wcong} (without
using its inverse) gives the desired identity for the actual comb:
\begin{equation}
 \boxed{\displaystyle W_{\rm post}(t)=
       \sum_{j=0}^1 X_j\otimes T_j+
       \sum_{z\in\mathcal Z} X_z\otimes T_z .}
 \label{eq:boundaryW}
\end{equation}
Every initial state is positive and subnormalized and every future
Choi factor is that of a CPTP map. Equation~\eqref{eq:record}
therefore gives equality of the complete intervention record for
arbitrary CP outcomes and terminal measurements, not just a
separable Choi state or a prescribed list of trajectories.
A private register of at most six values suffices; no minimality
claim is made.

\subsection{All lower retentions}

For \(0<u<1\), \(t>0\). For \(0\leq\eta\leq t\), set
\(r=\eta/t\); the physical channels obey \(\D_t\circ\D_r=\D_\eta\).
Keep the ensemble \eqref{eq:X} and replace the conditional future
channel for each label \(x\) by \(\Lambda_x\circ\D_r\).
The extra depolarization occurs after the unchanged actual
intervention, on its returned system. Each composition is CPTP,
and the resulting process is exactly \(W_{\rm post}(\eta)\).
Thus the entire region \(\eta\leq t\) has a classical-memory
realization, including \(\eta=0\). Together with
\eqref{eq:negative}, this proves the exact post-intervention
interior threshold.

\section{Singular angles and operational witnesses}
\label{sec:endpoints}

At \(s=0\), \(c=\pm1\); the first collision leaves a product
state, and \(U_\theta\) is \(I\) or \(Z\otimes Z\).
At \(c=0\), \(s=\pm1\); the first collision produces the product
\(-\ii s\ket{01}\). The environment is then independent of \(A\)
at the sole intervention, even if the second collision can generate
entanglement. For either endpoint, pre-slot noise on one qubit
preserves the product and post-slot noise merely changes the future
channel. In each case \(W=\rho_A'\otimes J(\Lambda)\) for a
state \(\rho_A'\) and CPTP map \(\Lambda\), a one-label memoryless
realization. No inverse of a singular \(R\) or \(F\), or division
by \(t\) when \(u=1\), is used. The six-label boundary formulas
also remain finite (zero-weight labels are omitted). These
endpoint arguments complete Theorem~\ref{thm:main}.

For the negative regions a vector \(v\) with
\(v^\dagger W^{T_A}v<0\) defines a physical-process witness
\(G=(\proj v)^{T_A}\), satisfying
\(\tr(GW)<0\), \(\tr(GW_{\CM})\geq0\).
The complete intervention assumed in this work permits its evaluation
by linear combination of real outcome probabilities. Any positive
operator on \(AB\), scaled sufficiently small that its output
partial trace is at most \(I_A\), is a CP trace-nonincreasing
Choi operator. It can be completed to a physical instrument, e.g.,
by a replacement-output map satisfying the residual trace
constraint. Such operators span Hermitian operators on \(AB\);
terminal effects span those on \(C\). Their tensor products with
the transpose in \eqref{eq:tester} thus span the witness space.
This does not guarantee a witness in any narrower intervention
menu, nor a uniform spectral gap towards a singular angle.

\section{Temporal placement and relation to prior work}

The before- and after-intervention thresholds coincide at
\(u=1/2\) but are different functions of the angle. In particular at
\(u=3/4\), the post threshold is \(t=1/7\). At retention
\(\eta=1/3\) the system depolarizing channel is entanglement
breaking, yet after the intervention the full comb remains NPT.
Environmental or pre-intervention system noise at the same retention
does admit CM. Conversely, for \(u<1/2\) the post-intervention
threshold exceeds \(1/3\).
These observations show that entanglement breaking of the returned
system need not remove memory retained in an unobserved environment.

The mathematical distinction is explicit: the pre-intervention
factor in \eqref{eq:actualpre} is \(3\eta-1\), whereas the
post-intervention factor in \eqref{eq:postdet} is
\(\eta(1+u)+u-1\). A description that specifies only system
depolarization between collisions must clarify its placement
relative to the open intervention before assigning a threshold.
The theorem concerns the orders in Table~\ref{tab:placement};
it does not resolve the intended wording of an earlier ambiguous
source.

Giarmatzi and Costa~\cite{Giarmatzi2021} analyze initialized
two-time processes with precisely the causal separation between
the incident system and the remaining channel legs; their
interacting-qubit example uses a transverse-field Ising
Hamiltonian. Their separable-initial-state construction
anticipates the general pre-slot sufficiency logic but does not
settle this exchange circuit with noise on the returned system.
Nery \emph{et al.}~\cite{Nery2021} identify the ordered bipartite
direct-cause state/channel mixture with classical-memory processes
(Appendix A, Eq.~(77)) and explicitly exhibit a separable
ordered process that is not direct-cause (Sec.~7, Eq.~(61)).
Taranto \emph{et al.}~\cite{Taranto2024} establish the strict
separation between CM and structural separability, already
for two-time processes (Lemma 4 and Eq.~(18)).
These results explain why positivity and normalization of the
overall separable comb do not suffice and why
\eqref{eq:kraus}--\eqref{eq:boundaryW} are necessary for the
positive-side argument here. Our fixed-order CM statement is
not a claim about more general mixtures of causal models.

The model-specific contribution is the exact threshold and
conditional-channel identity for the initialized two-exchange
circuit. The operational CM definition, general NPT witnessing
logic, and entanglement-breaking construction are established
ingredients. No general CM/PPT equivalence, priority claim,
experimental realization, or performance claim is intended.

\section{Post-intervention phase-covariant noise: an exact PPT region
and failure of classical-memory sufficiency}
\label{sec:phase}

We now change only the noise on the returned system in the
post-intervention circuit of Table~\ref{tab:placement}. All initialization,
collisions, visible interventions, terminal effects and the operational
CM definition \eqref{eq:CM} are fixed. In this section write
\(h=\cos\theta\), \(s=\sin\theta\), \(u=s^2\), \(v=h^2=1-u\),
so that \(c\) can denote the affine translation of the noise
(rather than the cosine used in the preceding sections).
We work at \(0<u<1\). Let \(\mathcal N\) be the real phase-covariant
qubit channel with Bloch action
\begin{equation}
 (x,y,z)\longmapsto (ax,ay,bz+c),\qquad a\geq0,
 \qquad p=\frac{1+b+c}{2},\quad q=\frac{1-b+c}{2}.
 \label{eq:pcmap}
\end{equation}
Here \(p,q\) are output ground-state probabilities for the respective
inputs \(\ket0,\ket1\).
A known axial rotation can be removed by input unitary composition:
on reference \(B\) it gives local unitary conjugation and on each
conditional future channel it gives a CPTP precomposition. Neither
PPT nor CM membership changes.

\subsection{Physical Choi and the exact PPT region}

On matrix units the diagonal images of \(\mathcal N\) are
\(\operatorname{diag}(p,1-p)\) and \(\operatorname{diag}(q,1-q)\);
off-diagonal units are multiplied by \(a\).
Consequently its Choi matrix has diagonal \((p,1-p,q,1-q)\),
with the only possible off-diagonal entries \((0,3),(3,0)\) equal
to \(a\) in zero-based order. Its output trace is identity.
Positivity is precisely
\begin{equation}
 0\leq p,q\leq1,\qquad 0\leq a,\qquad a^2\leq p(1-q).
 \label{eq:pccp}
\end{equation}
Equivalently, with \(a\geq0\),
\(|b|+|c|\leq1\) and \(4a^2\leq(1+b)^2-c^2\).
In particular, signed longitudinal contraction \(b\) is allowed.

For clarity on placement, let \(K_\mu\) be any Kraus family of
\(\mathcal N\). With the actual state amplitudes \(\psi_{je}\)
from \eqref{eq:psi}, define
\begin{align}
 z_{\mu g}(j,k,l)
 &=\sum_{e,d}\psi_{je}(K_\mu)_{dk}(U_\theta)_{(l,g),(d,e)},\
 W_{\mathcal N}&=\sum_{\mu,g}\proj{z_{\mu g}}.
 \label{eq:pcamplitude}
\end{align}
The sum over \(l,g\) uses unitarity of \(U_\theta\); the subsequent
sum over \(d,\mu\) uses Kraus completeness. Thus
\(W_{\mathcal N}\geq0\),
\(\tr_C W_{\mathcal N}=\rho_A\otimes I_B\),
and \(\tr W_{\mathcal N}=2\), with the same probability link
\eqref{eq:tester} for arbitrary complete instruments.

Equivalently the map on reference \(B\) has Kraus \(K_\mu^T\):
\(X\mapsto\sum_\mu K_\mu^T X K_\mu^*\).
It is CP and unital since
\(\sum_\mu K_\mu^T K_\mu^*=(\sum_\mu K_\mu^\dagger K_\mu)^T=I\).
It is generally \emph{not} the Schr\"odinger map \(\mathcal N\).
If \(B=0,1\) label the bare diagonal blocks, the new blocks are,
respectively, \(p\) times the old zero block plus \(1-p\) times
the old one block, and \(q\) times the old zero block plus \(1-q\)
times the old one block. Off-diagonal blocks scale by \(a\).

Use the reference coordinate of \eqref{eq:F}--\eqref{eq:J}, now with
\(F=\left(\begin{smallmatrix}0&-\ii s\\h&0\end{smallmatrix}\right)\).
Write \(J_{\mathcal N}^{\rm ref}\) for the auxiliary operator obtained
from \eqref{eq:pcamplitude} with \(\ket I\) instead of \(\ket\psi\);
for brevity in this section let \(J=J_{\mathcal N}^{\rm ref}\).
It has trace four, \(\tr_C J=I_A\otimes I_B\), and
\begin{equation}
 W_{\mathcal N}=B_F J B_F^\dagger,\qquad B_F=F\otimes I_{BC}.
 \label{eq:pccongruence}
\end{equation}
This is a coordinate change only, not an extra input or a physical
filter. Since \(F\) is invertible at the stipulated interior angles,
\(W_{\mathcal N}^{T_A}=(F^*\otimes I)J^{T_A}(F^T\otimes I)\)
preserves positive semidefiniteness. Likewise an inverse congruence
on a CM process transforms the positive first factors only, leaving
every conditional channel and its trace condition intact. For the
target \(J\) those first factors sum to identity and have total trace two.

Expanding the two bare reference amplitude vectors
\(\ket0+h\ket3-\ii s\ket5\) and
\(-\ii s\ket2+h\ket4+\ket7\) in zero-based \(ABC\) order, then
using the reference block rule, gives
\begin{equation}
 \operatorname{diag} J=\big(u+vp,v(1-p),u+vq,v(1-q),vp,1-vp,vq,1-vq\big).
 \label{eq:pcdiag}
\end{equation}
The possible nonzero strict upper entries, with all others zero,
are
\begin{equation}
\begin{array}{c|rrrrrr}
 (i,j)&(0,3)&(0,5)&(2,4)&(2,7)&(3,5)&(4,7)\\ \hline
 J_{ij}&ha&\ii s(2p-1)&-\ii hsa&\ii s(2q-1)&\ii hsa&ha
\end{array}
\label{eq:pcentries}
\end{equation}
The lower entries are conjugates. Transpose \(A\) alone: the isolated
entries at indices 2 and 5 are \(u+vq\) and \(1-vp\); the other
blocks, on \((0,3,6)\) and \((1,4,7)\), are respectively
\begin{align}
 K_1&=\begin{pmatrix}
 u+vp&ha&\ii hsa\\
 ha&v(1-q)&\ii s(1-2q)\\
 -\ii hsa&-\ii s(1-2q)&vq
 \end{pmatrix},\label{eq:pck1}\\
 K_2&=\begin{pmatrix}
 v(1-p)&-\ii s(2p-1)&-\ii hsa\\
 \ii s(2p-1)&vp&ha\\
 \ii hsa&ha&1-vq
 \end{pmatrix}.\label{eq:pck2}
\end{align}

\begin{theorem}[Exact phase-covariant PPT region]
\label{thm:pcppt}
For \(0<u<1\), subject to \eqref{eq:pccp}, the actual post-intervention
comb \(W_{\mathcal N}\) is PPT across \(A\,|\,BC\) if and only if,
with \(\ell=u/(1+u)\) and \(r=1/(1+u)\),
\begin{equation}
 \boxed{\begin{gathered}
 \ell\leq p,q\leq r,\\
 a^2\leq (p+u/v)(r-q),\qquad
 a^2\leq (1-q+u/v)(p-\ell).
 \end{gathered}}
 \label{eq:pcppt}
\end{equation}
\end{theorem}
\begin{proof}
The bottom two-by-two subblock \(D\) of \(K_1\) has nonnegative
diagonals and
\begin{equation}
 \det D=v^2q(1-q)-u(1-2q)^2=(1+u)^2(q-\ell)(r-q).
\end{equation}
Therefore \(\ell\leq q\leq r\) is necessary. Let \(w=ha(1,\ii s)\)
be the coupling row. Direct multiplication gives
\(w\operatorname{adj}(D)w^\dagger=va^2(1+u)^2(q-\ell)\).
For \(\ell<q<r\) the Schur complement is
\(u+vp-va^2/(r-q)\), yielding the first bound on \(a^2\).
The full determinant is
\((1+u)^2v(q-\ell)[(p+u/v)(r-q)-a^2]\).

Put \(t=r-\ell=v/(1+u)\).
At \(q=\ell\) one has \(D=tdd^\dagger\) with
\(d=(1,-\ii s)^T\), and \(w=ha d^\dagger\) lies in its row space.
The pseudoinverse complement is
\(u+vp-va^2/t\), since
\(D^+=dd^\dagger/[t(1+u)^2]\).
At \(q=r\), \(D=tee^\dagger\) with
\(e=(-\ii s,1)^T\), and \(w\) is in its row space only if \(a=0\).
This is exactly the endpoint value of the first inequality; positivity
then follows directly. The reversal of all three coordinates of
\(K_2\) is exactly \(K_1\) with \((p,q)\) replaced by
\((1-q,1-p)\), giving the second bound and both endpoints.
The isolated entries are already nonnegative. This proves equivalence
for the full auxiliary partial transpose, hence for the physical
comb by \eqref{eq:pccongruence}.
\end{proof}

For the depolarizing slice \(a=\eta\),
\(p=(1+\eta)/2,q=(1-\eta)/2\), the interval in
\eqref{eq:pcppt} requires \(\eta\leq t\). The other inequalities
hold at \(\eta=t\) and convexity gives smaller retentions.
Thus this reproduces the post-intervention PPT threshold of
Theorem~\ref{thm:main}; the operational CM construction there remains
essential. Zero-temperature amplitude damping toward \(\ket0\)
has \(p=1\) (toward \(\ket1\), \(q=0\)), which violates the interval
at every interior \(u\), including a complete reset. The noise acts only
on the returned system, not on the environment carrying the initial
correlations.

\subsection{A rational physical PPT point outside the operational CM cone}

\begin{theorem}[PPT does not suffice for CM in this family]
\label{thm:pcexample}
At
\begin{equation}
 u=3/4,\quad h=1/2,\quad s=\sqrt3/2,\qquad
 (a,b,c)=(4/7,1/7,0),
 \label{eq:pcpoint}
\end{equation}
the noise is CPTP, the actual initialized trace-two comb is PPT,
and no realization of the form \eqref{eq:CM} exists.
\end{theorem}
\begin{proof}
Here \(p=r=4/7,q=\ell=3/7\).
A Kraus family of the physical noise is
\[
 \sqrt{4/7}I,\qquad \sqrt{3/7}\ket1\bra0,\qquad
 \sqrt{3/7}\ket0\bra1 .
\]
Their squared products sum to identity, and
\(a^2=p(1-q)=16/49\).
The two upper bounds in \eqref{eq:pcppt} are both \(25/49\).
For an explicit check the auxiliary \(J\) has diagonal
\begin{equation}
 (25/28,3/28,6/7,1/7,1/7,6/7,3/28,25/28).
\end{equation}
Its upper entries in the order of \eqref{eq:pcentries} are
\((2/7,\ii\sqrt3/14,-\ii\sqrt3/7,-\ii\sqrt3/14,
\ii\sqrt3/7,2/7)\).
Both blocks in its partial transpose have characteristic polynomial
\(\lambda(112\lambda^2-128\lambda+9)/112\), whose two nonzero
roots are positive (positive sum and product, and real roots).
The isolated entries are \(6/7\).
The partial transpose annihilates the orthogonal vectors
\begin{equation}
 g_0=\ket{001}-\ii s\ket{100},\qquad
 g_1=-\ii s\ket{011}+\ket{110},\qquad
 \|g_0\|^2=\|g_1\|^2=7/4 .
 \label{eq:pckernels}
\end{equation}
Thus it has rank six; the same PPT property holds for physical
\(W_{\mathcal N}\).

Suppose a CM decomposition exists. Pull back by
\eqref{eq:pccongruence} and split each positive first factor
spectrally into normalized pure states, keeping its channel unchanged.
Then \(J=\sum_j w_j Q_j\), with \(w_j\geq0\), \(\sum_j w_j=2\),
and
\begin{equation}
 Q=\proj{\alpha}\otimes T,\qquad \alpha=(A_0,A_1)^T,
 \quad \|\alpha\|=1,\quad T\geq0,\quad \tr_C T=I_B
 \label{eq:pcpure}
\end{equation}
for each generic component.
Every \(Q^{T_A}\) is positive, so each term of nonzero weight
annihilates both kernel vectors in \eqref{eq:pckernels}.
(The conclusion holds almost everywhere for a continuous ensemble.)
Write \(x=|A_0|^2\), \(d_0=x+u(1-x)\), \(d_1=ux+1-x\).
Contracting \(g_0,g_1\) with the bra of \(\alpha^*\) on \(A\)
gives the two nonzero vectors \((-\ii s A_1,A_0)^T\) at \(B=0\)
and \((A_1,-\ii s A_0)^T\) at \(B=1\) of squared norms
\(d_0,d_1\), respectively. Their orthogonal unit vectors are
\begin{equation}
 f_0=\frac{(A_0^*,-\ii s A_1^*)^T}{\sqrt{d_0}},\qquad
 f_1=\frac{(-\ii s A_0^*,A_1^*)^T}{\sqrt{d_1}}.
 \label{eq:pcf}
\end{equation}
Positivity forces each diagonal \(B\) block of \(T\) to be
supported along its \(f_j\); individual TP fixes its trace to one,
hence \(T_{00}=\proj{f_0},T_{11}=\proj{f_1}\).
The diagonal-block null vectors also annihilate the whole positive
matrix, so \(T_{01}=k\ket{f_0}\bra{f_1}\), with \(|k|\leq1\).
But individual TP further requires its trace to vanish and
\begin{equation}
 |\langle f_1|f_0\rangle|=s\,|2x-1|/\sqrt{d_0d_1}.
 \label{eq:pcoverlap}
\end{equation}
Hence \(k=0\) unless \(x=1/2\).
This condition is not imposed by separability alone.

Define the real linear functional on Hermitian matrices
\begin{equation}
 L(Y)=\operatorname{Re}Y_{03}-\operatorname{Im}Y_{05}/s.
 \label{eq:pcL}
\end{equation}
For each component on the face,
\(Q_{05}=\ii s x(1-x)/d_0\) and
\(|Q_{03}|=x\sqrt{x(1-x)}|k|/\sqrt{d_0d_1}\).
If \(x\ne1/2\), the first term of \(L\) vanishes and \(L(Q)\leq0\).
If \(x=1/2\), the magnitude of that first term is at most
\(1/[2(1+u)]=\operatorname{Im}Q_{05}/s\).
Thus \(L(J)\leq0\) for every CM operator on this common face.
However the actual point has \(L(J)=2/7-1/7=1/7>0\).
This excludes every allowed CM ensemble. In particular the obstruction
uses TP on each conditional channel, not a test of generic
\(2\times4\) separability.
\end{proof}

\subsection{A global finite-penalty dual certificate}

A face inequality alone is not a global dual witness. Fix the
parameters \(u,s\) and vectors of \eqref{eq:pcpoint} and
\eqref{eq:pckernels}, and set, for Hermitian \(Y\),
\begin{align}
 E(Y)&=g_0^\dagger Y^{T_A}g_0+g_1^\dagger Y^{T_A}g_1,\
 \mathcal D_{\CM}(Y)&=\tr(Y)/64+M E(Y)-L(Y),
 \qquad M=3\cdot10^{12}.
 \label{eq:pcdual}
\end{align}

\begin{theorem}[Global CM dual inequality]
\label{thm:pcdual}
For every component \(Q\) of form \eqref{eq:pcpure},
\(\mathcal D_{\CM}(Q)\geq0\).
Consequently this inequality holds for every positive weighted
CM sum, without requiring a particular first marginal.
At \eqref{eq:pcpoint} its value is \(-9/112\).
\end{theorem}
\begin{proof}
Let \(e=E(Q)\geq0\) and
\(P=\proj{0}_B\otimes\proj{f_0}+\proj{1}_B\otimes\proj{f_1}\),
with \(f_0,f_1\) as in \eqref{eq:pcf}. The contractions of the
kernel vectors computed above apply also when \(e>0\):
\begin{align}
 e &= d_0\tr[(I-\proj{f_0})T_{00}]
       +d_1\tr[(I-\proj{f_1})T_{11}],\
 \tau&=\tr[(I-P)T]\leq e/u ,
\end{align}
because \(d_0,d_1\geq u\).
Put \(T'=PTP\) and \(D=\|T-T'\|_1\).
Splitting into the two off-diagonal blocks and the discarded
positive diagonal block yields
\begin{equation}
 D\leq 2\sqrt{2\tau}+\tau\leq2\sqrt{2e/u}+e/u .
 \label{eq:pcproj}
\end{equation}
Indeed, the off-diagonal block factors as
\(PT^{1/2}T^{1/2}(I-P)\). By the Hilbert--Schmidt inequality its
trace norm is bounded by
\[
 \sqrt{\tr(PT)\tr((I-P)T)},\qquad \tr T=2 .
\]
Write
\(T'_{jj}=t_j\proj{f_j}\) and
\(T'_{01}=k\ket{f_0}\bra{f_1}\).
Positivity and the diagonal trace-one condition on the original
\(T\) give \(0\leq t_0,t_1\leq1\),
\(t_0\geq1-e/u\) and \(|k|\leq\sqrt{t_0t_1}\leq1\).
We do not assume that \(T'\) is TP: using \(\tr T_{01}=0\),
trace-norm duality with \(\ket1\bra0\otimes I_C\) gives
\begin{equation}
 |k|s|2x-1|/\sqrt{d_0d_1}=|\tr T'_{01}|\leq D.
 \label{eq:pcapproxTP}
\end{equation}
For \(Q'=\proj\alpha\otimes T'\), tensoring with the pure first
factor preserves the trace norm of the difference. Therefore
\begin{align}
 |L(Q)-L(Q')|&\leq (1+1/s)D\leq3D,\
 L(Q')&\leq
 \frac{x\sqrt{x(1-x)}|k|}{\sqrt{d_0d_1}}
 -\frac{t_0 x(1-x)}{d_0}.
 \label{eq:pclbound}
\end{align}
The weak inequality is needed at \(D=0\).

If \(0\leq e\leq10^{-12}\), then \eqref{eq:pcproj} gives
\(D<10^{-5}\).
For \(|x-1/2|\geq1/1000\), \eqref{eq:pcapproxTP} implies
\(|k|\leq1000D\) since \(s>1/2\) and \(\sqrt{d_0d_1}\leq1\).
The positive term in \eqref{eq:pclbound} is at most \(|k|\)
(by the unit-vector component bound), so
\[
 L(Q)\leq1003D<1003/100000<1/32.
\]
Again the first inequality is weak, including at zero error.
For \(|x-1/2|<1/1000\), instead use \(|k|\leq1\) and
\(t_0\geq1-e/u\) to obtain
\[
 L(Q')\leq\frac{x(1-x)}{d_0}
 \left[\sqrt{\frac{x}{1-x}\frac{d_0}{d_1}}-1+e/u\right].
\]
Here \(x/(1-x)\leq501/499<1.005\),
\(d_0/d_1\leq3501/3499<1.001\).
Their product is less than \(1.007\), and hence so is its
square root. Since \(x(1-x)/d_0\leq1/3\), whether the bracket is
positive or negative, we have
\[
 L(Q)\leq(0.007+e/u)/3+3D<1/32 .
\]
These are rational constant comparisons; no PSD tolerance is used.

If \(e>10^{-12}\), positivity and \(\tr Q=2\) imply that the
magnitude of each off-diagonal entry is at most one (by the
two-entry geometric-mean bound). Thus
\(L(Q)\leq1+1/s<3<M e\).
Together both cases give \(L(Q)\leq1/32+M E(Q)\).
Since \(\tr Q=2\), this is the desired dual inequality, and
positive sums or integrals preserve it. At the rational point
\(E(J)=0\), \(L(J)=1/7\), \(\tr J=4\); hence
\begin{equation}
 \mathcal D_{\CM}(J)=1/16-1/7=-9/112.
 \label{eq:pcnegative}
\end{equation}
\end{proof}

For an explicit Hermitian representative, in zero-based order put
\begin{align}
 G_L&=\tfrac12(\ket3\bra0+\ket0\bra3)\nonumber\\
    &\quad -\tfrac{1}{2\ii s}(\ket5\bra0-\ket0\bra5),\
 G_E&=(g_0g_0^\dagger+g_1g_1^\dagger)^{T_A},\
 G_{\rm ref}&=I_8/64+M G_E-G_L .
\end{align}
The trace pairings give \(L\) and \(E\) with exactly the signs of
\eqref{eq:pcL} and \eqref{eq:pcdual}.
Define the physical witness
\begin{equation}
 G_{\rm phys}=(B_F^{-1})^\dagger G_{\rm ref} B_F^{-1}.
 \label{eq:pcphysdual}
\end{equation}
It satisfies \(\tr(G_{\rm phys}W_{\CM})\geq0\) for every
operational CM process: inverse congruence preserves all positive
first factors and TP channels. For the actual trace-two point
\(\tr(G_{\rm phys} W_{\mathcal N})=-9/112\).
This is an observable linear functional of the complete allowed
instrument record, not an assumption of a filter. As in
Sec.~\ref{sec:endpoints}, any positive \(AB\) test operator,
sufficiently rescaled, is a trace-nonincreasing CP Choi operator
completable by a replacement subchannel for the residual trace
effect. These tests and terminal effects span the Hermitian space
via \eqref{eq:tester}. The witness can thus be evaluated through
linear combinations of probabilities of complete instruments.
Its large finite penalty is deliberately conservative; no optimized
robustness, statistical separation, or finite-shot efficiency is claimed.

\subsection{A strictly CP, strictly PPT nonunital perturbation}

Keep the same angle and let \(\mathcal R(X)=\tr(X)
\operatorname{diag}(15/28,13/28)\). Its parameters are
\(p=q=15/28\), \(a=b=0\), \(c=1/14\).
The noise Choi is positive definite and its reference comb has
positive definite partial transpose, because \(p,q\) lie strictly
inside \((\ell,r)=(3/7,4/7)\), \(a=0\), and both Schur complements
and isolated entries are positive. Form the channel
\begin{equation}
 \mathcal N_\epsilon=(1-\epsilon)\mathcal N+\epsilon\mathcal R,
 \qquad \epsilon=10^{-16}.
 \label{eq:pcmix}
\end{equation}
Both Choi positivity of the noise and PPT of the actual comb are now
strict, by affine dependence on the noise and positive definiteness
of the replacement summand. Its Bloch parameters are exactly
\begin{equation}
 a=(1-\epsilon)4/7,\quad b=(1-\epsilon)/7,\quad
 c=\epsilon/14\ne0 .
\end{equation}
Let \(J_R\) denote its replacement reference operator before mixing.
Since \(g_0,g_1\) are orthogonal with squared norms \(7/4\) and
\(J_R^{T_A}\geq0\) has trace four,
\(E(J_R)\leq7\); also \(L(J_R)=-1/14\).
Writing \(J_\epsilon=(1-\epsilon)J+\epsilon J_R\), the same
global dual witness gives
\begin{equation}
 \mathcal D_{\CM}(J_\epsilon)
 \leq-9/112+\epsilon(3/14+21\cdot10^{12})
 <-78/1000<0 .
 \label{eq:pcmixbound}
\end{equation}
The conservative bound is sufficient. Direct exact arithmetic
gives \(E(J_R)=7/16\), and for this very same perturbation the
physical witness value is
\[
 -\frac{11231624999999997}{140000000000000000}.
\]
Thus the distinction is not confined to a singular PPT face or a
rank-deficient noise Choi: strict inequalities and continuity give
a nonempty relative open neighborhood of physical parameters at
the fixed angle. We do not optimize its size or determine the
complete CM region.

\subsection{Scope and exact reproducibility}

The established general failure of PPT or structural separability
to characterize classical memory is not new: Nery
\emph{et al.}~\cite{Nery2021}, Sec.~7, Eq.~(61), give a separable
ordered process outside the direct-cause class, and their Eq.~(72)
gives a valid PPT entangled ordered process. The latter already
excludes a generic PPT criterion. Taranto
\emph{et al.}~\cite{Taranto2024}, Lemma~4 and Eq.~(18), likewise
distinguish structural separability from the channel-normalized
realization. The interacting-qubit example in Giarmatzi and
Costa~\cite{Giarmatzi2021} (Eqs.~(8)--(9)) uses Bell initialization
and transverse-field Ising evolution, not this returned-system
noise circuit.

Here the distinction is demonstrated \emph{within} the fixed
initialized exchange family of Theorem~\ref{thm:main}, changing
only post-intervention noise from isotropic to phase covariant.
The isotropic CM/PPT equality therefore does not survive this
change. No structural separability classification of the example,
general PPT/CM classification, or priority claim is made.

The accompanying \texttt{T123\_Rev2\_check.py} builds the physical
comb directly from \eqref{eq:pcamplitude}, using the specified
Kraus operators and the actual first-collision state. It checks
the congruence and all entries of the reference and physical
operators, exact PPT kernels and characteristic polynomials,
normalizations, the physical Hilbert--Schmidt witness value,
replacement positivity and the mixed-channel value. As an
independent check of the link convention, a complex trace-decreasing
instrument outcome with Kraus
\(\left(\begin{smallmatrix}1&\ii\\0&1\end{smallmatrix}\right)/3\)
and terminal effect
\(\left(\begin{smallmatrix}1&-\ii\\\ii&1\end{smallmatrix}\right)/2\)
gives exact circuit and Choi probabilities \(17/252\) at
\eqref{eq:pcpoint}, and \(73/1008\) with the replacement channel.
The analytic all-CM bound is Theorem~\ref{thm:pcdual}, not a
finite numerical search over channels.

\section{Exact operational CM on three axial slices and a real moment hull}
\label{sec:unitalcm}

We keep the initialized circuit, intervention and noise placement of
Section~\ref{sec:phase}, and now restrict to the fixed angle and unital
axial slice
\[
 h=1/2,\quad s=\sqrt3/2,\quad u=3/4,\quad v=1/4,\quad
 t=\frac{1-u}{1+u}=\frac17,\quad c=0,\quad a\geq0.
\]
Here \(b\) is signed. In \eqref{eq:pcmap} we have
\(p=(1+b)/2\), \(q=(1-b)/2\).
The CP and PPT conditions \eqref{eq:pccp}, \eqref{eq:pcppt} reduce to
\begin{equation}
 |b|\leq t,\qquad
 0\leq a\leq \min\left\{\frac{1+b}{2},
 \frac{\sqrt{(7+b)(t+b)}}{2}\right\}.
 \label{eq:unitalppt}
\end{equation}
In particular the combined cap is \(1/2\) at \(b=0\), \(4/7\) at
\(b=t\), and zero at \(b=-t\).
For each \(b\in[-t,t]\), denote by \(a_{\CM}(b)\) the maximum
nonnegative transverse retention for a CM realization of this
physical comb. We derive an exact membership representation of
the operational cone on this slice, and evaluate the boundary at
three values of \(b\), without claiming a closed-form phase diagram.

\subsection{A five-moment characterization with individually TP factors}

Use the reference \(J\) of \eqref{eq:pccongruence}. For clarity the
target diagonal and six possible strict upper entries become
\begin{align}
 \operatorname{diag}J&=(u+vp,vq,u+vq,vp,vp,1-vp,vq,1-vq),\\
 (J_{03},J_{05},J_{24})&=(ha,\ii sb,-\ii hsa),\notag\\
 (J_{27},J_{35},J_{47})&=(-\ii sb,\ii hsa,ha).
 \label{eq:unitalentries}
\end{align}
The order is zero-based \(ABC\). Operational CM means
\(J=\sum_j w_j\proj{\alpha_j}\otimes T_j\), as in
\eqref{eq:pcpure}, with normalized pure first factors,
\(w_j\geq 0\), \(\sum_j w_j=2\) and each \(T_j\) a channel Choi
operator. The physical probabilities of these labels are
\(w_j\|F\alpha_j\|^2\), with physical first states
\(F\alpha_j/\|F\alpha_j\|\). The marginal is the actual
\(\rho_A\); no extra input or filter is available to the experimenter.

\begin{theorem}[Exact real moment criterion]\label{thm:cm5}
Let \(0\leq x\leq1\), \(y=2x-1\), \(\tau=\sqrt{1-y^2}\), and
let \(r,q_0,d,e,f,g,k\) be real with
\begin{equation}
 M=\begin{pmatrix}
 r&-d&-f&g\\
 -d&1-r&k&-f\\
 -f&k&q_0&e\\
 g&-f&e&1-q_0
 \end{pmatrix}\succeq0.
 \label{eq:cm5lmi}
\end{equation}
Define the five real coordinates
\begin{equation}
 (A_1,A_2,A_3,A_4,A_5)=
 \left(y(r+q_0-1),r-q_0,g,\tfrac{\tau}{2}(d-e),\tau f\right).
 \label{eq:cm5mom}
\end{equation}
Then the unital axial comb at the stipulated angle is CM if and only
if a probability distribution over these atoms satisfies
\begin{equation}
 \mathbb E(A_1,A_2,A_3,A_4,A_5)=(u,vb,ha,sb,hsa).
 \label{eq:cm5target}
\end{equation}
At most six moment atoms, hence at most 48 private labels, suffice.
Neither number is a claim of minimality.
\end{theorem}

\begin{proof}
Write \(Z_\phi=\operatorname{diag}(1,e^{\ii\phi})\) and use standard
Pauli matrices \(X,Z\). The target is invariant under the conjugations
by \(G_\phi=Z_\phi\otimes Z_\phi\otimes Z_{-\phi}\) and
\(P_3=X\otimes X\otimes X\), and the real-linear involution
\(\Theta(Y)=(Z\otimes I_{BC})Y^*(Z\otimes I_{BC})\), where the star
here is entrywise conjugation. This follows from the entries above:
the conserved charge is \(A+B-C\), taking integer values
\(-1,0,1,2\); the flip reverses the charge up to a common shift and
conjugation with \(Z_A\) compensates the signs of the imaginary
entries. The phase average is exact over \(\phi=0,\pi/2,\pi,3\pi/2\).
The flip normalizes the phase group; conjugation reverses phases,
and the flip commutes with \(\Theta\) as maps on matrices.
Each maps product terms to product terms with individually CPTP
channel factors: unitary actions on the input and output preserve
the output trace, and entrywise conjugation replaces a channel by
one with conjugated Kraus matrices. It is not an antiunitary operation
on an unknown physical state.

For any pure factor choose the phase convention
\(\alpha_x=(\sqrt{x},\sqrt{1-x})^T\) using a continuous phase
conjugation before twirling. The exact phase projection makes that
choice immaterial; at poles choose phase zero. On this real factor
\(G_\pi\Theta\) acts trivially on its density and sends
\(T\) to \((Z\otimes Z)T^*(Z\otimes Z)\).
Absorb the average with this alternative channel into \(T\)
itself, preserving positivity and individual TP.
The channel now has real entries of equal parity and imaginary
entries of unequal parity in the \(BC\) basis. Trace preservation
imposes the two diagonal block traces equal to one and
the off-block trace zero. Consequently
\[
 T=\begin{pmatrix}
 r&\ii d&\ii f&g\\
 -\ii d&1-r&k&-\ii f\\
 -\ii f&k&q_0&\ii e\\
 g&\ii f&-\ii e&1-q_0
 \end{pmatrix}
 =D_g M D_g^\dagger,qquad D_g=\operatorname{diag}(1,\ii,\ii,1).
\]
Conversely every matrix in \eqref{eq:cm5lmi} yields a legal channel:
\(\tr_C T=I_B\) by inspection, and unitary conjugation preserves PSD.

Let \(O(x,T)\) be the mean of the four phase-rotated products and
their \(P_3\)-conjugates. This uses at most eight product terms.
The charge projection leaves triples \(\{0,3,5\}\), \(\{2,4,7\}\)
and singleton indices 1 and 6. The phase and flip averaged first
factor is \(I_A/2\), so \(\tr_C(2O)=I_{AB}\).
Direct multiplication gives
\begin{align*}
 (2O)_{00}&=xr+(1-x)(1-q_0),&
 (2O)_{22}&=xq_0+(1-x)(1-r),\\
 (2O)_{03}&=g,&(2O)_{05}&=\ii\tau(d-e)/2,&
 (2O)_{24}&=-\ii\tau f .
\end{align*}
The flip pairs the other three strict upper entries with these;
the other diagonals follow from the output trace and flip. Thus
the diagonal of \(2O\) is
\[
 \frac12\bigl(1+A_1+A_2,1-A_1-A_2,1+A_1-A_2,1-A_1+A_2,
 \allowbreak 1-A_1+A_2,1+A_1-A_2,1-A_1-A_2,1+A_1+A_2\bigr),
\]
and the six strict upper entries in \eqref{eq:unitalentries} become
\((A_3,\ii A_4,-\ii A_5,-\ii A_4,\ii A_5,A_3)\).
Since \(J=2\mathbb E O\) when the probability weights are the
reference weights divided by two, matching all entries gives
\eqref{eq:cm5target}. Necessity applies to arbitrary CM ensembles;
sufficiency is the explicit reverse orbit construction and the
physical congruence \eqref{eq:pccongruence}.

The atom domain is compact: PSD and trace two bound every entry,
and \(x\) is in a closed interval. Its continuous five-coordinate
image has compact convex hull. Carath\'eodory's theorem in
\(\mathbb R^5\) gives at most six atoms. The ambient affine dimension
is indeed five: starting from \(M=I_4/2\), at \(x=1\) vary
\(r=q_0=1/2+\epsilon\) or
\(r=1/2+\epsilon,q_0=1/2-\epsilon\), separately; at \(x=1/2\)
vary \(g=\epsilon\), or \(d=-e=\epsilon\), or \(f=\epsilon\),
separately. All are legal for sufficiently small \(\epsilon>0\)
and generate five independent directions from zero.
The bound does not claim a six-atom minimum. Compactness includes
continuous ensembles and ensures a finite representation even on
a singular face.
\end{proof}

The criterion is a finite-dimensional exact convex moment hull
rather than a relaxation by generic separability. In particular the
constraints in \eqref{eq:cm5lmi} cannot be replaced by positivity
with only an averaged output trace. A finite semialgebraic
description uses six atoms with nonnegative weights summing to one,
\(\tau\geq0\), \(\tau^2=1-y^2\), and PSD principal minors.
For later use, simultaneous reversal on \(B,C\) and
\(y\mapsto-y\) send \(r\mapsto1-q_0\), \(q_0\mapsto1-r\),
\(d\mapsto-e\), \(e\mapsto-d\), leaving \(f,g,k\) fixed.
This preserves all five moments and positivity/TP, since
\(D_g\) commutes with reversal. Thus one may verify moment-atom
inequalities on \(0\leq y\leq1\) only. This is not a symmetry
identifying \(b\) with \(-b\).

\subsection{Sharp signed longitudinal endpoints}

\begin{theorem}[Signed endpoints]\label{thm:cmends}
At the stipulated angle and \(c=0\), the sharp CM boundary satisfies
\[
 a_{\CM}(-1/7)=0,\qquad a_{\CM}(1/7)=2/7.
\]
\end{theorem}
\begin{proof}
At \(b=t\), both vectors in \eqref{eq:pckernels} annihilate
\(J^{T_A}\) for the entire physically allowed \(a\) interval, as
follows from \eqref{eq:pck1}--\eqref{eq:pck2} with
\(p=4/7,q=3/7\). The support and individual TP argument of
Section~\ref{sec:phase} therefore applies to every CM decomposition
on that face, not just to \eqref{eq:pcpoint}. In detail, for a pure
first factor \(\alpha=(A_0,A_1)^T\), \(x=|A_0|^2\), the contracted
kernel vectors force the normalized diagonal block states \(f_0,f_1\)
of \eqref{eq:pcf}; the offblock has form
\(\kappa\ket{f_0}\bra{f_1}\), \(|\kappa|\leq1\).
Their overlap \eqref{eq:pcoverlap} and TP imply \(\kappa=0\)
unless \(x=1/2\). With \(d_0=x+u(1-x)\) and \(d_1=ux+1-x\),
the atom has
\[
 Q_{05}=\ii s x(1-x)/d_0,\qquad
 |Q_{03}|=x\sqrt{x(1-x)}|\kappa|/\sqrt{d_0d_1}.
\]
For the equator the second magnitude is at most \(1/[2(1+u)]\),
equal to \(\operatorname{Im}Q_{05}/s\); away from it
\(Q_{03}=0\). Thus \eqref{eq:pcL} is nonpositive termwise,
giving \(ha-b\leq0\) on this face and \(a\leq2t\).
This is a face inequality, not a global unrestricted dual.

For sufficiency, use probability \(3/4\) on a moment atom with
\(x=1,T=\operatorname{diag}(1,0,1,0)\), and \(1/4\) on
an equatorial atom \(x=1/2\) with
\[
 (r,q_0,d,e,f,g,k)=
 (4/7,3/7,2\sqrt3/7,-2\sqrt3/7,2\sqrt3/7,4/7,3/7).
\]
Its channel is \(\proj{V}\), where
\(V=(1,-\ii s,-\ii s,1)^T/\sqrt{1+u}\) is the vector of the
unitary with columns \((1,-\ii s)^T,(-\ii s,1)^T\) divided by
\(\sqrt{1+u}\). Thus TP holds, not just PSD. The two atom moments
are \((1,0,0,0,0)\), \((0,1/7,4/7,2\sqrt3/7,2\sqrt3/7)\).
Weighted by the specified probabilities they give
\eqref{eq:cm5target} at \((a,b)=(2t,t)\).
There are two pole replacement labels and four phased unitary
labels, since the equatorial channel is reversal invariant.
Reference weights are \(3/4\) per pole, \(1/8\) per phase;
physical probabilities are \(3/16,9/16\) for the two poles
and \(1/16\) for each phase. Input dephasing with transverse
multiplier \(a/(2t)\) extends the realization to every
\(0\leq a\leq 2t\); it leaves the diagonal \(B\)-blocks fixed and
scales the transverse entries. It is individually CPTP.

At \(b=-t\), \eqref{eq:unitalppt} forces \(a=0\).
Use the same pole and weights, and equatorial atom
\[
 (r,q_0,d,e,f,g,k)=
 (3/7,4/7,-2\sqrt3/7,2\sqrt3/7,0,0,0).
\]
Its channel is block diagonal with normalized output vectors
\((s,\ii)^T/\sqrt{1+u}\), \((\ii,s)^T/\sqrt{1+u}\);
each block is PSD rank one with trace one. It gives the required
moments \((u,-vt,0,-st,0)\). Alternatively input \(X_B\) on
\(J(0,t)\) swaps its two diagonal blocks and gives \(J(0,-t)\),
a legal precomposition of every channel. This does not identify
general signed \(b\) at nonzero \(a\).
\end{proof}

In particular the interval \(2/7<a\leq4/7\) at \(b=t\) is
physically CP and PPT but operationally non-CM. The
kernel budget used in the face proof is, throughout this unital slice,
\[
 E(J)=g_0^\dagger J^{T_A}g_0+g_1^\dagger J^{T_A}g_1
     =(1+u)^2(t-b)=7/16-49b/16 .
\]
The unnormalized vectors are those of \eqref{eq:pckernels}.
At interior \(b\) this is positive, so the termwise support
argument does not transfer.

\subsection{Sharp center: a global moment support inequality}

\begin{theorem}[Exact center]\label{thm:cmcenter}
For \(b=0\) on the same fixed unital slice,
\[
       a_{\CM}(0)=\frac{\sqrt7}{10}.
\]
CM holds precisely for \(0\leq a\leq\sqrt7/10\). In particular
\(\sqrt7/10<a\leq1/2\) is physically CP and PPT but non-CM.
\end{theorem}

We prove a global bound before giving its matching construction.
Use the scalar constants (the capital letters here are not qubit
leg names)
\begin{align*}
 z&=\frac{2}{5\sqrt7},\qquad Q=\frac{5}{\sqrt{21}},\qquad
 P=-zQ=-\frac{2\sqrt3}{21},\\
 A&=\frac{179}{147}=P^2+Q^2,\qquad
 n=\frac{20\sqrt7}{147}=-2PQ,\\
 L&=\frac{163}{147},\qquad m=-\frac{16}{147},\qquad l=\frac{53}{49}.
\end{align*}
Then \(L+m=1\), \(L-m=A\), \(l=m+Q^2\).
We claim for every atom in Theorem~\ref{thm:cm5}
\begin{equation}
 lA_1+mA_2+nA_3+2PA_4+2QA_5\leq L .
 \label{eq:cmcenterdual}
\end{equation}
For a fixed latitude the left side is \(\tr(H_y M)\), where
\[
 2H_y=\begin{pmatrix}
 ly+m&-P\tau&-Q\tau&n\\
 -P\tau&-ly-m&0&-Q\tau\\
 -Q\tau&0&ly-m&-P\tau\\
 n&-Q\tau&-P\tau&-ly+m
 \end{pmatrix}.
\]
Put \(ZI=Z\otimes I\), \(XZ=X\otimes Z\) in the gauge basis.
All allowed \(M\) satisfy
\begin{equation}
 \tr M=2,\qquad \tr(ZI M)=0,\qquad \tr(XZ M)=0.
 \label{eq:cmcentertrace}
\end{equation}
These are exactly the diagonal block trace and off-block trace
conditions in the real gauge. In particular the last one requires
\(M_{02}=M_{13}\), not an averaged condition.
For each \(y\) it suffices to construct the positive matrix
\begin{equation}
 S_y=LI_4+(\chi-ly)ZI+\beta XZ-2H_y\succeq0,
 \label{eq:cmcenterS}
\end{equation}
since \(\tr(S_yM)=2L-2\tr(H_yM)\geq0\).
The multipliers \(\chi,\beta\) may depend on the latitude because
they multiply true individual constraints.

Write \(\beta=\tau B_0\) and reorder into \((0,3,1,2)\).
The outer, coupling and inner blocks are
\begin{align*}
 O_y&=\begin{pmatrix}A-(2ly-\chi)&-n\\-n&A+(2ly-\chi)\end{pmatrix},\\
 H&=\begin{pmatrix}P&Q+B_0\\Q-B_0&P\end{pmatrix},\\
 S_y&=\begin{pmatrix}O_y&\tau H\\\tau H^T&D\end{pmatrix},\qquad
 D=\operatorname{diag}(1+\chi,1-\chi).
\end{align*}
When \(|\chi|<1\), the scaled Schur complement is
\begin{equation}
 N=(1-\chi^2)O_y-(1-y^2)H
           \operatorname{diag}(1-\chi,1+\chi)H^T .
 \label{eq:cmcenterN}
\end{equation}
The multiplying scalar \(1-\chi^2\) is then strictly positive.
The following two parameter choices prove the bound on the full
nonnegative latitude interval. Reflection after
Theorem~\ref{thm:cm5} handles negative latitudes.

\paragraph{First branch, \(0\leq y\leq2/3\).}
Choose \(\chi=7y/6\), \(B_0=-\kappa y\), with
\(\kappa=173\sqrt{21}/735\).
Equivalently
\(\kappa=[2l-(7/6)(1+P^2-Q^2)]/(2Q)\).
Then \(|\chi|\leq7/9\) and exact expansion of
\eqref{eq:cmcenterN} gives
\begin{align}
 N_{00}&=\frac{y^2(2514036y^3-2931312y^2-1847461y+2116862)}{1852200},
 \notag\\
 N_{11}&=-\frac{y^2(2514036y^3+2931312y^2-1847461y-2116862)}{1852200},
 \notag\\
 N_{01}&=\frac{\sqrt7\,y^2(1038y^2-713)}{6615},
 \notag\\
 \det N&=-\frac{y^4(7y-6)(7y+6)}{3430644840000}
             (359148y^2-470623)(359148y^2-248023).
 \label{eq:cmbranch1}
\end{align}
For \(0<y\leq2/3\), \(7y-6<0\), \(7y+6>0\) and both
quadratic factors are negative because
\(359148(4/9)<248023<470623\).
Thus \(\det N>0\). Near zero \(N_{00}/y^2\) tends to the positive
\(2116862/1852200\); the continuous diagonal cannot cross zero
where the determinant is positive. Hence \(N\) is positive
definite for \(0<y\leq2/3\). At zero every entry vanishes,
so \(S_0\) is PSD (rank two). No singular division by \(y\).

\paragraph{Second branch, \(2/3\leq y\leq1\).}
Choose \(\chi=y\), \(B_0=-Q(1-z^2)=-57\sqrt{21}/245\).
For \(y<1\) the inner block is positive definite. The exact
polynomials are
\begin{align}
 N_{00}&=57(y-1)(y+1)(171y-179)/8575,\notag\\
 N_{11}&=-57(y-1)(y+1)(871y-521)/8575,\notag\\
 N_{01}&=228\sqrt7\,y(y-1)(y+1)/1715,\notag\\
 \det N&=-3249(y-1)^3(y+1)^2(151741y-93259)/73530625 .
 \label{eq:cmbranch2}
\end{align}
On \([2/3,1)\), \(N_{00}>0\) because both
\(y-1\) and \(171y-179\) are negative, and \(\det N>0\)
because \(151741(2/3)>93259\). At \(y=1\) use the original
matrix, not division by a vanishing determinant: \(\tau=0\),
inner block \(\operatorname{diag}(2,0)\), outer block
\[
 \begin{pmatrix}2(L-l)&-n\\-n&2(l-m)\end{pmatrix}.
\]
It is rank one PSD with null vector \((1,z)^T\). Equivalently
the original \(S_y\) is continuous up to the endpoint, giving
PSD by closedness. The two branches cover every latitude, also
their common boundary. Strict positivity holds for \(0<|y|<1\)
after reflection. This proves \eqref{eq:cmcenterdual} without a
latitude grid or an optimality assumption about a selected
channel subclass.

At \(b=0\) substitute \eqref{eq:cm5target} into the averaged
inequality:
\[
 lu+(n+2Qs)ha\leq L,qquad
 L-lu=25/84,\quad n+2Qs=125\sqrt7/147 .
\]
The upper bound is therefore \(ha=\mathbb E g\leq\sqrt7/20\),
or \(a\leq\sqrt7/10\). In particular the denominator 10 is
outside the square root.

\subsection{Matching CPTP pole and equator at the center}

For the sharp lower side take probability \(w=175/228\) on the
pole \(y=1\) and \(1-w=53/228\) on the equator \(y=0\).
Their channel matrices in the real gauge are
\begin{align}
 M_p&=\begin{pmatrix}1&0&0&z\\0&0&0&0\\
          0&0&1-z^2&0\\z&0&0&z^2\end{pmatrix},
 \label{eq:cmcenterpole}\\
 M_e&=\begin{pmatrix}r&0&-f&g\\0&q_0&k&-f\\
          -f&k&q_0&0\\g&-f&0&r\end{pmatrix},
 \label{eq:cmcentereq}\\
 r&=49/106,\quad q_0=57/106,\quad g=zr=7\sqrt7/265,\notag\\
 f&=57\sqrt{21}/530,\quad k=-zq_0=-57\sqrt7/1855 .
 \notag
\end{align}
The pole is not a replacement channel. Its outer block is rank
one PSD and \(1-z^2=171/175>0\); the two diagonal trace
sums are one and off-block trace is zero. In the actual gauge
\(T_p=D_g M_p D_g^\dagger\) it has Kraus matrices
\(\operatorname{diag}(1,z)\) and \(\sqrt{1-z^2}\ket0\bra1\).
Its two positive Choi eigenvalues are \(179/175,171/175\).

For the equatorial matrix, \(r+q_0=1\), all trace constraints hold,
and simultaneous reversal gives two two-dimensional parity blocks
\[
 \begin{pmatrix}r(1\pm z)&\mp f\\\mp f&q_0(1\mp z)\end{pmatrix}.
\]
They have positive diagonals and determinant zero because
\(f^2=rq_0(1-z^2)\). Hence \(M_e\) is PSD rank two, with
nonzero eigenvalues \(1\pm8\sqrt7/1855\);
\(T_e=D_g M_e D_g^\dagger\) is an individually TP
channel. The two atom moments are
\((1-z^2,z^2,z,0,0)\), \((0,r-q_0,g,0,f)\), with exact identities
\begin{align*}
 w(1-z^2)&=3/4,\qquad w z^2+(1-w)(r-q_0)=0,\\
 w z+(1-w)g&=\sqrt7/20,\\
 (1-w)f&=\sqrt{21}/40=s\sqrt7/20 .
\end{align*}
Both fourth moments vanish. Thus all five target moments
are reproduced at \((a,b)=(\sqrt7/10,0)\), with a physical
noise channel by \eqref{eq:unitalppt}. The matrices also satisfy
exact complementary slackness \(S_1 M_p=0\), \(S_0 M_e=0\) in
the original order of \eqref{eq:cmcenterS} (or after permuting
both factors consistently). These equations follow by multiplying
the stated matrices; the checks below verify them entrywise.
No floating eigenvalue tolerance is used.

The pole and equator are six actual labels: first factors
\(\ket0,\ket1\), with channels \(T_p\),
\((X\otimes X)T_p(X\otimes X)\) respectively, each with reference
weight \(w\); and for \(\zeta\in\{1,\ii,-1,-\ii\}\),
\(\alpha_\zeta=(1,\zeta)^T/\sqrt2\) with
\(T_{e,\zeta}=U_\zeta T_e U_\zeta^\dagger\),
\(U_\zeta=\operatorname{diag}(1,\zeta)\otimes
\operatorname{diag}(1,\zeta^*)\), weight \((1-w)/2\).
The pole channels are phase invariant and the equatorial
channel is reversal invariant, so the flip merely permutes the
four equatorial labels. Product-unitary channel conjugations
preserve positivity and output trace. The reference weights sum
to two. Applying \(F\) only on the first factor gives normalized
physical preparations \(F\alpha/\|F\alpha\|\) and the probabilities
\[
 \frac{175}{912},\quad\frac{175}{304},\quad
 \frac{53}{912},\quad\frac{53}{912},\quad
 \frac{53}{912},\quad\frac{53}{912}.
\]
They sum to one, the physical marginal is \(\operatorname{diag}(u,v)\),
and the channels remain the actual channel factors. All labels are
chosen before the instrument.

The full reference matrix has diagonal
\((7,1,7,1,1,7,1,7)/8\) and the nonzero strict upper entries
\[
 J_{03}=J_{47}=\sqrt7/20,\qquad
 J_{24}=-\ii\sqrt{21}/40,\quad J_{35}=\ii\sqrt{21}/40 .
\]
For the physical matrix the diagonal is
\((3,21,3,21,7,1,7,1)/32\), and its nonzero strict upper entries
are
\[
 W_{03}=3\sqrt7/80,\quad W_{06}=3\sqrt7/160,\quad
 W_{17}=-3\sqrt7/160,\quad W_{47}=\sqrt7/80 .
\]
The lower entries are conjugates; all other entries vanish.
These specify all 64 entries in each matrix. Thus the reproduction
matches every instrument outcome and terminal effect using the
link \eqref{eq:tester}, not a limited collection of tests.
For smaller \(a\geq0\) at \(b=0\), precompose each conditional
channel with input dephasing of transverse multiplier
\(a/(\sqrt7/10)\). It preserves its TP condition and scales only
the required transverse entries. This supplies the interval below
the bound and completes the proof of Theorem~\ref{thm:cmcenter}.

For comparison, the earlier replacement-pole construction
at \(b=0\) with weights \(3/4,1/4\), equatorial
\(r=q_0=1/2,d=e=0,g=1/\sqrt7,f=\sqrt3/(2\sqrt7),k=-g\)
is legal: the parity block determinants vanish by
\(g^2+f^2=1/4\). It attains \(a=1/\sqrt{28}\);
the exact center is larger by a factor \(7/5\).
The old attainable point is not an optimum assumption.

\subsection{Equality face and limits of the sharp classification}

The support inequality \eqref{eq:cmcenterdual} applies to the
entire unital moment hull. It gives an upper bound for other
\(b\) upon substituting the target moments, not a matching phase
boundary. In fact this particular certificate cannot attain a
matching nonzero-\(b\) point. Strict positivity of \(S_y\)
at every \(0<|y|<1\) forces the atoms of any saturated mixture
to lie at poles or equator (almost everywhere for a continuous
ensemble). At \(y=1\), the kernel of \(S_1\) is spanned by
\((1,0,0,z)^T\) and the basis vector at index 2.
The constraints \eqref{eq:cmcentertrace} force the only
supported channel to be \(M_p\): its diagonal sums fix
\(M_{00}=1\), \(M_{33}=z^2\), \(M_{22}=1-z^2\);
since \(M_{13}=0\) the cross-kernel coefficient is zero by
\(M_{02}=M_{13}\). The negative pole is its reflected partner.
The pole probability is thus fixed at \(u/(1-z^2)=w\).

At the equator the rank-two dual has kernel spanned by vectors
\[
 v_+=(1,-(P+Q),-(P+Q),1)^T,\quad
 v_-=(1,-(P-Q),P-Q,-1)^T .
\]
Reversal averaging preserves all moments at \(y=0\) and removes
cross-parity coefficients. Each parity sector is individually
CPTP after normalization:
\(M_\pm=r_\pm v_\pm v_\pm^T\),
\(r_\pm=1/[1+(P\pm Q)^2]\). Its second moment is
\(2r_\pm-1\) and fourth moment \(\pm f_\pm\), with
\(f_+=(P+Q)r_+>0\), \(f_-=(Q-P)r_->0\).
The TP trace fixes the normalized parity mixture. As the pole
weight is fixed, the slope of its allowed fourth-to-second
moment changes along the support face is
\[
 \frac{f_++f_-}{2(r_+-r_-)}=\frac{53\sqrt3}{28}
       \ne \frac{s}{v}=2\sqrt3.
\]
The target line and the saturation line meet at the center
already constructed and have different slopes. No \(b\ne0\)
can saturate this same certificate. Compactness of the moment
hull excludes an unattained saturation at fixed \(b\).
No alternate certificate is asserted or evaluated here.

\paragraph{Scope and reproducibility.}
Theorems~\ref{thm:cm5}--\ref{thm:cmcenter} preserve the
causal normalization and the complete earlier physical proofs.
They provide three independently checked sharp points
\[
 \begin{array}{c|ccc}
 b&-1/7&0&1/7\\\hline
 a_{\CM}(b)&0&\sqrt7/10&2/7
 \end{array}
\]
and an exact five-moment membership criterion. A complete
open-interval phase diagram is not claimed. There is no extension
to another angle, nonunital translation, unknown phase, general
separability classification, minimal memory dimension, or
statistical efficiency. Individual conditional TP is the essential
operational constraint; the general failure of structural
separability and PPT as operational CM tests is already known
\cite{Nery2021,Taranto2024}. The new results concern this initialized
physical exchange family.

The accompanying \texttt{T123\_Rev3\_check.py} and
\texttt{T123\_Rev3\_independent\_check.py} implement exact symbolic
checks of constants, full Schur matrices and factored determinants,
all five moments, positivity/TP, complementary slackness, and
every entry of the reference and physical operators. The independent
check builds the actual circuit with identity, phase and jump
Kraus terms rather than the Pauli expansion, confirms the signed
endpoint realizations, and replays the equality-face slope.
With the complex outcome/effect of Section~\ref{sec:phase},
the direct physical and Choi probabilities at the new center are
both \(5/72-\sqrt7/720\).
The complete analytic sign argument covers the continuum of
latitudes; exploratory numerical discovery of the candidate is
not used as a certificate. All earlier exact checkers and the
original public artifacts are retained in the reproducibility
archive.

\section{Conclusion}

The physical initialized exchange comb admits classical memory
exactly up to the noise-placement-dependent thresholds in
Theorem~\ref{thm:main}; the singular exchange angles are
memoryless. The negative sides follow from NPT on the actual
causal cut and the positive sides follow from sequential
implementations. The nontrivial post-intervention boundary
is certified by the exact six-label identity
\eqref{eq:boundaryW}, with positive initial ensemble and
deterministic conditional channels. This model-specific equality
of classical memory and PPT is a consequence of that construction,
not a generic assertion about separable processes.

For general phase-covariant post-intervention noise the exact
PPT region is Theorem~\ref{thm:pcppt}. The rational point of
Theorem~\ref{thm:pcexample} is outside the CM cone despite PPT,
and Theorem~\ref{thm:pcdual} gives an explicit witness on the
complete operational cone. The strict nonunital perturbation
\eqref{eq:pcmix} confirms that the obstruction persists away from
the singular PPT face. These conclusions concern the specific
initialized exchange circuit and do not extend the depolarizing
CM-positive theorem to anisotropic noise.

Within the unital axial slice at \(u=3/4\), the exact moment hull
in Theorem~\ref{thm:cm5} uses individually CPTP channels and at
most six atoms. Theorems~\ref{thm:cmends} and~\ref{thm:cmcenter}
give three sharp values at \(b=-1/7,0,1/7\), respectively
\(0,\sqrt7/10,2/7\). These thresholds distinguish operational
classical memory from mere PPT positivity, including an interior
point of the PPT parameter range. The center certificate has no
matching nonzero-\(b\) interval; the exact hull does not constitute
an evaluated full phase diagram.

\paragraph{Reproducibility.}
The accompanying standalone Python script
\texttt{T123\_Rev1\_check.py} uses exact SymPy arithmetic to
build the physical process, verify normalization and the
determinant factors for all three noise placements, verify the
conditional-channel trace constraints and initial ensemble,
and compare all 64 physical comb entries at the post-slot
boundary. It also checks both signs of the singular angles.
The analytic proof does not rely on numerical tolerances or
optimization. The additional exact direct-amplitude checks are in
\texttt{T123\_Rev2\_check.py}; these are separate from the
unchanged Rev1 checker.

The new Section~\ref{sec:unitalcm} is supported by the separate
exact scripts \texttt{T123\_Rev3\_check.py} and
\texttt{T123\_Rev3\_independent\_check.py}; both are included
alongside the actual unmodified prior canonical archive.

\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author’s direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}